\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,hyperref,url}
\calclayout
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,
 pdftitle={Permanent minimization on Brualdi's family of faces},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\per}{\operatorname{per}}
\newcommand{\RR}{\mathbb R}
\newcommand{\one}{\mathbf 1}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title[Permanent minimization on Brualdi's family]{Permanent minimization on Brualdi's family of faces}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\email{jon@coracle.us}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint, v1.0. CC BY 4.0.
\href{https://doi.org/10.5281/zenodo.25108867}{doi:10.5281/zenodo.25108867}.}
\date{December 11, 2026}
\begin{document}

\newcommand{\Om}{\Omega}
\newcommand{\op}{\mathrm{op}}
\newcommand{\fa}{\alpha_n}
\newcommand{\xs}{X_*}
\newcommand{\ps}{p_*}
\newcommand{\E}{\mathcal E}
\newcommand{\cC}{\mathcal C}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\sph}{R_n}
\newcommand{\innerR}{\widehat R_n}

\begin{abstract}
Among doubly stochastic matrices of order $n$ with every diagonal entry
except the first prescribed to be zero, we determine the minimum permanent
and the unique matrix attaining it. For every $n\ge4$ this matrix is positive
at every allowed position. This proves cohesion for Brualdi's family.
We give a quantitative gap throughout the face. The global step uses a
property of the full Birkhoff polytope. A lower bound for the permanent
on one sphere about the uniform matrix extends to its exterior.
In fact the sphere minima increase strictly with the radius.
On the sphere we combine matching estimates with integer weighted squares
in orders $4$ through $21$. Inside the sphere we estimate the Taylor
expansion on the tangent space of the face. All orders from $60$ onward
admit a uniform analytic proof.
\end{abstract}
\maketitle

\section{The minimum and its stability}\label{sec:main}
A support matrix is \emph{cohesive} if some doubly stochastic matrix
minimizing the permanent on its face is positive at every allowed
position. Brualdi~\cite{B} singled out a particularly simple support.
Write $J_n$ for the all-ones matrix, use labels $0,\ldots,n-1$ and put
\[
 C_n=J_n-I_n+E_{00},\qquad P=J_n/n,\qquad
 \fa=\frac{n!}{n^n}.
\]
Let $\Om_n$ be the polytope of nonnegative real $n\times n$ matrices
with all line sums one, and put
$\Om(C_n)=\{X\in\Om_n:X_{ii}=0,\ 1\le i<n\}$.
We use the Frobenius norm. Let $d_j$ count derangements of $j$ objects.
In particular $d_0=1$, $d_1=0$ and
\begin{equation}\label{eq:der}
 d_j=j d_{j-1}+(-1)^j,\qquad
 d_j=(j-1)(d_{j-1}+d_{j-2})\quad(j\ge2).
\end{equation}
These follow by inclusion-exclusion.

\begin{theorem}\label{thm:main}
Let $n=m+1\ge4$ and set
\begin{equation}\label{eq:star}
 \begin{aligned}
 D&=m d_m+(m-1)d_{m-1},\\
 t&=\frac{(m-1)d_{m-1}}D,\qquad
 a=\frac{d_m}D,\qquad b=\frac{d_m+d_{m-1}}D,\\
 \xs&=\begin{pmatrix}
 t&a\one^T\\ a\one&b(J_m-I_m)
 \end{pmatrix},\qquad \ps=d_m b^m .
 \end{aligned}
\end{equation}
Then $\xs$ is the unique minimizer of the permanent on $\Om(C_n)$.
It has full allowed support and permanent $\ps$. For every $X$ on the face,
\begin{equation}\label{eq:gap}
 \per X-\ps\ \ge\
 \frac{\fa}{50}\min\left\{\norm{X-\xs}^2,\frac1{24m}\right\}.
\end{equation}
\end{theorem}

\subsection{Scope and antecedents}
Minc's Problem~14 asks for a characterization of cohesive supports
\cite{Mlist}. Theorem~\ref{thm:main} resolves the family $C_n$ in
orders at least four. The general characterization remains open.
A related property is \emph{barycentricity}, meaning that the average of
the supported permutation matrices is a minimizer.
Song~\cite{Song} established nonbarycentricity here. We recover it below.

The candidate in \eqref{eq:star} has a history. Hong, Jun, Kim and
Song~\cite[p.~128]{H} attribute the local candidate to Minc~\cite{M}.
Their Theorem~4 proves cohesion at order four. On p.~132 they ask whether
minimality of the uniform off-diagonal matrix on the zero-diagonal face
would imply cohesion of $C_n$ for $n\ge4$. Their Proposition~8 gives
positivity at the exceptional position under that hypothesis. Our proof
gives all allowed positions unconditionally. See also the account in
\cite[pp.~337--338]{CW}. Lavi~\cite{L14} announces the exact unique
minimizer for $n=5$. We give one proof for all orders, in particular
for the cases $n\ge6$.

For clarity, the denominator printed below (1) in \cite[p.~128]{H}
equals $\per C_n-\per C_{n-1}=D$, since $\per C_j=d_j+d_{j-1}$.
The tail entry there requires $\per C_{n-1}/D$ by the row sums. The
printed numerator $\per C_n$ appears to be a slip. The order-four
matrix displayed on p.~130 agrees with \eqref{eq:star}.
The exceptional entry satisfies
\[
 \frac1n-t=\frac{m(m-1)d_{m-2}}{nD},
\]
which vanishes at $n=4$ and is positive for $n\ge5$.

Lavi's work on the zero-diagonal minimum \cite{L0} is central to our
method. We use its centered matching expansion, tensor estimates and
bounds by polarization, and give the arguments needed here.
The proof below is independent of the zero-diagonal minimum theorem
and its finite certificates. In particular we work on the whole
polytope at a single radius in each order. We use graphs to evaluate
weighted squares there. For the inner estimate the central matrix acts
by two scalars on $\one^\perp$, and the distinguished position breaks
the full permutation symmetry. A contraction with one distinguished
entry and a reduction to five types of pairs of edges handle this loss
of symmetry.

\subsection{The invariant line}
Let $X(u)$ denote the matrix in \eqref{eq:star} with parameters
\[
 u,\qquad a(u)=\frac{1-u}{m},\qquad
 b(u)=\frac{m-1+u}{m(m-1)},\qquad 0\le u\le1.
\]
It gives exactly the points of the face fixed by simultaneous permutations
of the $m$ tail labels. In particular $X(t)=\xs$. Splitting bijections
according to whether they fix $0$ gives
\begin{equation}\label{eq:line}
 p(u):=\per X(u)=u b(u)^m d_m+a(u)^2 b(u)^{m-1}d_n .
\end{equation}
The cofactor $c_{ij}$ is the permanent with row $i$ and column $j$
deleted. On the line,
\[
 c_{00}=d_m b(u)^m,\qquad
 c_{01}=c_{10}=a(u)b(u)^{m-1}(d_m+d_{m-1}).
\]
Indeed the second class counts $d_n/m$ choices by symmetry. Comparing
the expansions in rows $0,1$ yields
$(m-1)b(u)(c_{12}-c_{01})=u(c_{00}-c_{01})$.
Thus
\begin{equation}\label{eq:deriv}
 \begin{aligned}
 p'(u)&=c_{00}-2c_{01}+c_{12}\\
 &=\left(1+\frac{u}{(m-1)b(u)}\right)
 b(u)^{m-1}\frac{D}{m(m-1)}(u-t).
 \end{aligned}
\end{equation}
All allowed cofactors at $\xs$ therefore agree. Expanding one row
gives $\per\xs=\ps$. The derivative in every direction of the face
vanishes. Also $0<t\le a\le b$ by \eqref{eq:der}, and
\begin{equation}\label{eq:zero}
 \ps<p(0)=\frac{d_n}{(n-1)^n}.
\end{equation}

The barycenter is on this line with parameter $d_m/(d_n+d_m)$.
Equality with $t$ would imply
$r^2=(m-1)(r+1)$ for the positive rational $r=d_m/d_{m-1}$.
The monic equation makes $r$ an integer, and then $r+1$ divides $1$,
which is impossible. Equation~\eqref{eq:deriv} already rules out
barycentricity.

\begin{remark}
The transition at four is sharp. At order three put $x=X_{12}$,
$y=X_{21}$ and $s=x+y$. The margins give $X_{00}=s-1$ and $1\le s\le2$.
Expanding yields $\per X=s+(2s-5)xy$. For fixed $s$ the unique
minimum has $x=y$. On this line \eqref{eq:deriv} holds for $m=2,t=0$,
so the unique minimum is at $(J_3-I_3)/2$, on the boundary.
\end{remark}

\subsection{Two comparisons}
The proof uses row averaging at a local minimum in the full polytope.
The next section explains why a sphere about $P$ then suffices
to control its entire exterior. The radii in the proof are
\begin{equation}\label{eq:radii}
 \sph=
 \begin{cases}
 r_n/1000 &4\le n\le11,\\
 \lfloor 10800/\sqrt m\rfloor/10000&12\le n\le21,\\
 27/(25\sqrt m)&n\ge22,
 \end{cases}
 \quad
 \innerR=
 \begin{cases}
 \sph & n\le11,\\
 27/(25\sqrt m)&n\ge12,
 \end{cases}
\end{equation}
where $(r_4,\ldots,r_{11})=(543,510,480,450,430,410,400,390)$.
Rounding down gives rational input for the square certificates
and leaves $\sph\le\innerR$.

\begin{proposition}[Outer comparison]\label{pr:outer}
For $X\in\Om_n$ with $\norm{X-P}=\sph$,
\[
 \frac{\per X-\ps}{\fa}>\frac{1}{1200m}.
\]
\end{proposition}

\begin{proposition}[Inner comparison]\label{pr:inner}
For $X\in\Om(C_n)$ with $\norm{X-P}\le\innerR$,
\[
 \frac{\per X-\ps}{\fa}\ge\frac1{50}\norm{X-\xs}^2.
\]
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main} from the comparisons]
Apply Lemma~\ref{lem:sphere} below with threshold
$\ps+\fa/(1200m)$ and Proposition~\ref{pr:outer}.
This gives \eqref{eq:gap} throughout the exterior.
The interior is covered by Proposition~\ref{pr:inner}.
The bound is strict over $\ps$ away from $\xs$.
All allowed entries of $\xs$ are positive.
\end{proof}

\section{From a sphere to its exterior}\label{sec:sphere}

We record the two-row inequality in the form used in the
Alexandrov--Fenchel proof of the van der Waerden bound
\cite{E,V}. The sphere-to-exterior lemma needs only the inequality.

\begin{lemma}\label{lem:af}
Fix $n-2$ nonnegative rows, $n\ge2$. Let $B(x,y)$ be the permanent
after adjoining the rows $x,y$. For nonnegative $x,y$,
\[
 B(x,x)B(y,y)\le B(x,y)^2.
\]
\end{lemma}
\begin{proof}
By continuity suppose all rows are strictly positive.
Apply the directional derivatives corresponding to the fixed rows
to $\prod_i z_i$. By expansion the result is $B(z,z)/2$.
At each stage the homogeneous polynomial $f$ has nonnegative coefficients
and is nonzero when all $\operatorname{Im}z_i>0$.
Indeed this holds initially. For a positive direction $r$,
$g(u)=f(z+ur)$ has degree $\deg f$ since $f(r)>0$.
All its roots $\lambda$ are strictly below the real axis. Thus
$g'(0)/g(0)=\sum_\lambda(-\lambda)^{-1}$ has strictly negative
imaginary part, proving the induction. Now $B(x+uy,x+uy)$ is a real
quadratic with no zero in the upper half-plane. Its roots are real,
so its discriminant is nonnegative.
\end{proof}

\begin{lemma}\label{lem:sphere}
Let $n\ge2$, $R\ge0$ and $c\in\RR$. If $\per X>c$ on the sphere
$\norm{X-P}=R$ in $\Om_n$, then $\per X>c$ everywhere in $\Om_n$
with $\norm{X-P}\ge R$.
\end{lemma}
\begin{proof}
Otherwise minimize the permanent on the compact exterior and, among
the minimizers, choose $Y$ closest to $P$. Then $p=\per Y\le c$ and
$\norm{Y-P}>R$. Hence $Y$ is a local minimizer on $\Om_n$. Its
permanent is positive by Hall's theorem, since any set of rows sends
its mass to at least as many columns.

For two rows $x,y$ consider the classical averaging operation
\cite{MN}
\begin{equation}\label{eq:mix}
 x_h=(1-h)x+hy,\qquad y_h=hx+(1-h)y \qquad(0\le h\le1).
\end{equation}
With all other rows fixed, its permanent is
\begin{equation}\label{eq:affine}
 p+h(1-h)\big(B(x,x)+B(y,y)-2p\big).
\end{equation}
The bipartite support of $Y$ must be connected. Each component has
as many rows as columns by the line sums. If $x,y$ come from distinct
components, repeating either row leaves too few rows to cover one
component's columns. Both repeated-row permanents vanish, contradicting
local minimality in \eqref{eq:affine}.

We give the local cofactor argument explicitly
\cite{London,M75,Hedrick}. Let $c_{ij}$ be the cofactors of $Y$,
and set $V_{ij}=Y_{ij}(c_{ij}-p)$. Expansion along each line gives
zero margins for $V$. Both signs of a small step in this direction
are feasible. Taking the derivative gives
\[
 0=\sum_{ij}c_{ij}V_{ij}=\sum_{ij}Y_{ij}(c_{ij}-p)^2 .
\]
Thus all supported cofactors equal $p$. Each missing edge closes a
simple even cycle through the support. Perturb with alternating signs,
starting with a plus on that edge. The one-sided derivative
$c_{ij}-p$ is nonnegative. Consequently all cofactors are at least $p$.

For any two rows we now have $B(x,x),B(y,y)\ge p$ by expansion along
the replaced row. Lemma~\ref{lem:af} forces equality for both.
Thus \eqref{eq:mix} preserves the permanent. Some pair is unequal
since $Y\ne P$. Mixing this pair decreases the squared distance to $P$
by $2h(1-h)\norm{x-y}^2$. For sufficiently small $h>0$ the resulting
matrix stays in the exterior, contrary to the choice of $Y$.
\end{proof}

\begin{remark}
Lavi~\cite[Lemma~5.1]{LR} uses a related two-row variation to prove
concavity of sphere minima in the squared radius on the real affine
space of prescribed margins. Here nonnegativity can forbid varying
past the original pair in one direction. The local cofactor inequalities
and Lemma~\ref{lem:af} supply the equality needed for the inward step
in the polytope. The lemma makes no monotonicity assertion on individual
rays. In particular, taking $R=0$ and letting $c$ increase to
$\fa=\per P$ recovers the van der Waerden lower bound.
\end{remark}

\subsection{Strict increase of sphere minima}
The same proof has a useful consequence for the full polytope.
We give it separately since the face comparison only needs
Lemma~\ref{lem:sphere}.

\begin{corollary}\label{cor:shell}
The uniform matrix is the only local minimum of the permanent on
$\Om_n$. Every nonempty permanent sublevel in $\Om_n$, open or closed
at its upper endpoint, is connected. If $g:\Om_n\to\RR$ is continuous
and $g(P)\le r<g(X)$, there is a $Y\in\Om_n$ with $g(Y)=r$ and
$\per Y<\per X$. In particular the minimum permanent over
$\norm{X-P}=\rho$ in $\Om_n$ is strictly increasing for
$0\le\rho\le\sqrt{n-1}$.
\end{corollary}
\begin{proof}
The local argument in Lemma~\ref{lem:sphere} shows that at any local
minimum all two-row averages preserve the permanent.
For a strictly positive matrix, equality in Lemma~\ref{lem:af}
forces the two rows to be proportional
\cite[Theorem~2.1 and Remark~2.3]{V}. Thus a positive local minimum
has identical rows and equals $P$. At a boundary local minimum choose
a zero entry and a row positive in the same column. Mix these two rows
with $0<h<1/2$ sufficiently small to stay inside the minimizing
neighborhood. This gives another local minimum, since its value is
unchanged. It has fewer zero entries and the two rows still differ.
Iteration would produce a positive local minimum different from $P$.
This proves the first claim, with the case $n=1$ immediate.

If a closed sublevel were separated into two nonempty relatively open
parts, each part would be compact. A minimum on either part would be
a local minimum on $\Om_n$, since points outside the sublevel have
larger value. Both parts would contain $P$. The strict sublevels
follow by taking nested unions. Now $X\ne P$, so there is an
$X'$ arbitrarily close to $X$ with $\per X'<\per X$ and $g(X')>r$.
The closed sublevel at $\per X'$ contains both $X'$ and $P$.
Apply continuity on this connected set.

Finally $\norm{X-P}^2=\norm X^2-1\le n-1$. Every radius in the
stated interval is attained on the segment to a permutation matrix.
Apply the preceding claim with $g(X)=\norm{X-P}$ at a minimizing
matrix on the larger sphere.
\end{proof}

This conclusion compares minima over entire spheres. It gives no comparison along a prescribed segment from $P$.

\section{Centered matching estimates}\label{sec:match}
For a matrix $Y$ let $\sigma_k(Y)$ be the sum of all order-$k$
subpermanents, with $\sigma_0=1$. Define
\[
 A_k=\frac{n^k(n-k)!}{n!},\qquad H_k(Y)=A_k\sigma_k(Y).
\]
Completing a matching of $k$ selected entries gives
\begin{equation}\label{eq:matching}
 \frac{\per(P+Y)}{\fa}=\sum_{k=0}^n H_k(Y).
\end{equation}
On the sphere put $X=P+RZ$ with $R=\sph$, $\norm Z=1$ and all
row and column sums of $Z$ zero. In particular $H_1(Z)=0$.
We recall the coefficient estimates used below from
\cite[\S\S3--4 and Appendix~E.1]{L0} and
\cite[Lemmas~3.1 and~3.3, \S4.1]{LR}, including proofs to fix all
normalizations.

\subsection{Polarization and the tail}
Let $\E_{n,k}$ be the maximum of $|e_k(x)|$ for real unit vectors
$x\perp\one$, where $e_k$ is the elementary symmetric polynomial.
For $k\ge2$ we have
\begin{equation}\label{eq:Ek}
 \E_{n,k}^2=\max_{1\le j<n}
 \frac{\big([w^k](1+(n-j)w)^j(1-jw)^{n-j}\big)^2}
      {(n j(n-j))^k}.
\end{equation}
To see the two-value reduction \cite[Theorem~2]{KKR}, choose the
sign of $e_k$ attaining the absolute maximum. Among maximizers choose
one maximizing the squared norm of the coefficient vector of
$f(w)=\prod_i(w-x_i)$. Its two coefficients after the leading one
are $0,-1/2$. If there are at least three distinct roots, factor
$f=gh$ where $h$ contains one copy of each distinct root. For small
$\epsilon>0$, $h\pm\epsilon$ both have only real roots, by sign changes
near their simple roots at $\epsilon=0$. The polynomials
$g(h\pm\epsilon)$ still satisfy the two coefficient constraints.
Both maximize the chosen linear functional since their average does.
Strict convexity contradicts the secondary maximum. There are therefore
two coordinate values, and centering and normalization give
\eqref{eq:Ek}.

For the symmetric $k$-linear polarization $T_k$ of $e_k$ on $\one^\perp$,
Banach's theorem \cite[\S3, Hilfssatz~2]{Banach} gives
$\norm{T_k}=\E_{n,k}$. Here is a short proof. Among maximizing unit
tuples for $|T_k|$ maximize also the sum of squared pairwise inner
products. For any nonparallel pair write $v=\alpha s+\beta t$,
$w=\alpha s-\beta t$ with $s,t$ orthonormal and
$\alpha^2+\beta^2=1$. By symmetry the value on the pair is
$\alpha^2T_k(s,s,\ldots)-\beta^2T_k(t,t,\ldots)$.
Both repeated pairs must attain the norm. In their weighted average
with weights $\alpha^2,\beta^2$ the sum of squared inner products with
the remaining vectors is unchanged. The selected pair's squared inner
product increases to one. This contradicts the secondary maximum.
All vectors are parallel, as required.

\begin{lemma}\label{lem:tail}
Let $S_0=1$ and
$S_k=\sum_{h=2}^k\binom{k-1}{h-1}(h-1)S_{k-h}$ for $k\ge1$.
For $2\le k\le n$,
\begin{equation}\label{eq:tail}
 |H_k(RZ)|\le T_{n,k}(R):=
 R^k\E_{n,k}\min\{n^{k/2},A_k S_k\},\qquad S_k\le k!.
\end{equation}
\end{lemma}
\begin{proof}
Write $v_i$ for row $i$ of $Z$. The form $k!T_k$ sums products over
ordered distinct column choices. Hence $\sigma_k(Z)$ is the sum of
$T_k(v_{i_1},\ldots,v_{i_k})$ over ordered distinct rows.
The sum of the corresponding products of row norms is at most
$n!n^{-k/2}/(n-k)!$. Indeed, the row norms sum to at most $\sqrt n$,
and pairwise averaging cannot decrease their elementary symmetric
polynomial. This gives the first bound.

For the second, impose distinctness by summing over permutations of
the $k$ slots with their signs, requiring identical row labels on
each cycle. At a fixed row tuple this is the signed sum over its
stabilizer, one when all labels differ and zero otherwise.
Any permutation with a singleton cycle contributes zero after summation,
as $\sum_i v_i=0$. Regroup the remaining terms by the actual equality
partition of row labels. On a block of size $h$ the signed count of
derangements is $\det(J_h-I_h)=(-1)^{h-1}(h-1)$. Bound $T_k$ by its
norm times the product of norms and drop distinctness across blocks.
Each block costs at most $\sum_i\norm{v_i}^{h}\le1$ apart from its
weight. Selecting the block of the first position gives precisely the
recursion for $S_k$. Replacing $h-1$ by $(h-1)!$ counts permutations
with no singleton cycles, at most $k!$.
\end{proof}

\subsection{The first four degrees}\label{sub:quartic}
Impose distinctness on both sides of $k!\sigma_k(Z)$ by the same
signed permutation sum. In this expansion labels on different cycles
are unrestricted. Each block of size $h$ in a cycle partition now has
weight $(-1)^{h-1}(h-1)!$. Singleton blocks vanish by the margins.
Thus
\begin{equation}\label{eq:low}
 \sigma_2(Z)=1/2,\qquad \sigma_3(Z)=\frac23\sum_{ij} Z_{ij}^3,
 \qquad \sigma_4(Z)\ge-3/8.
\end{equation}
For the last assertion put $V=\sum Z_{ij}^4$, $K=\norm{ZZ^T}^2$,
and let $L$ be the sum of fourth powers of all row and column norms.
The single four-block and three pairings on each side give
\[
 24\sigma_4=36V-18L+3+6K .
\]
Here the two four-blocks yield $36V$, the mixed choices $-18L$,
the equal pairings $3$ and the unequal pairings $6K$.
For each unordered rectangle let $x,y$ be its diagonal products.
Set $W=\sum(x^2+y^2)$ and $T=\sum xy$. Separating equal row
and column indices gives $2W=1-L+V$ and $K=L-V+4T$. This gives
the identity of \cite[(3.18)]{LR},
\[
 \sigma_4+3/8=3V/4+\sum_{\text{rectangles}}(x^2+xy+y^2)\ge0 .
\]

\section{The outer comparison}\label{sec:outer}
Write $u=R^2$ and $G(X)=(\per X-\ps)/\fa$. In orders $n\ge22$
the preceding bounds suffice. For the smaller orders we use
nonnegativity of the entries of $X$ in weighted sums of squares.

\subsection{Orders 22 through 59}\label{sub:middle}
Since $RZ_{ij}\ge-1/n$, \eqref{eq:low} bounds the cubic term below
by $-2A_3u/(3n)$. Thus
\begin{equation}\label{eq:middle}
 G(X)\ge
 1-\frac{\ps}{\fa}+
 u\left(\frac{A_2}{2}-\frac{2A_3}{3n}-\frac{3A_4u}{8}\right)
 -\sum_{k=5}^n T_{n,k}(R).
\end{equation}
Evaluate \eqref{eq:Ek} and \eqref{eq:tail} with $u=(27/25)^2/m$.
The least resulting lower bound over these 38 orders exceeds
$45/10^6$, at $n=22$. This is greater than $1/(1200m)$ throughout.
For reproducibility, if $c_k$ denotes the coefficient in the numerator
of \eqref{eq:Ek} before squaring, logarithmic differentiation gives
\[
 c_0=1,\qquad c_1=0,\qquad
 k c_k=(2j-n)(k-1)c_{k-1}-j(n-j)(n-k+2)c_{k-2}.
\]
One may therefore use only integers before the division in \eqref{eq:Ek}.
For an upper bound on $T_{n,k}(R)$ we first compute its rational
square $a'/b'$ and take the least integer $l\ge0$ with
$l^2 b'\ge10^{24}a'$, divided by $10^{12}$. This convention is used
for all upper square roots in the primary checks.

\subsection{Orders from 60 onward}\label{sub:largeouter}
Cauchy's estimate on $|w|=\sqrt k$ gives
$\E_{n,k}\le(e/k)^{k/2}$. Indeed, for a centered unit vector $x$,
\[
 \prod_i|1+wx_i|^2
 \le\prod_i\exp(2x_i\Re w+|w|^2x_i^2)=\exp(|w|^2).
\]
Use $e<11/4$ by the exponential series.
For $k\ge20$ we claim
\begin{equation}\label{eq:high}
 T_{n,k}(R)/u\le 2k^2\,2^{-k}.
\end{equation}
If $n\le k^2$, use $u^{-1}(\sqrt{nu}\sqrt{e/k})^k$,
$u^{-1}<k^2$ and $\sqrt{nu}<11/10$.
If $n>k^2$, use
$\log A_k\le k(k-1)/(2(n-k+1))<1/2$, $S_k\le k^k$ and
$\sqrt u\le27/(25k)$. Then
\[
 A_k S_k (e/k)^{k/2} u^{(k-2)/2}
 \le 2 k^2\big((27/25)\sqrt{e/k}\big)^k .
\]
Both cases give \eqref{eq:high} since $(11/10)\sqrt{e/k}<1/2$.

All remaining losses per $u$ in \eqref{eq:middle}, using the
$A_k S_k$ choice in the tail, are bounded by their values at $n=60$
since $u$ and each $A_k$ are nonincreasing. At that order,
\begin{equation}\label{eq:constants}
 \begin{aligned}
 \frac{2A_3}{3n}+\frac{3A_4u}{8}
 &=\frac{190832}{9590155}<\frac1{50},\\
 \sum_{k=5}^{19} A_k S_k
 \left(\frac{11}{4k}\right)^{k/2}u^{(k-2)/2}
 + \frac{2(2\cdot20^2+4\cdot20+6)}{2^{20}}
 &<\frac3{100}.
 \end{aligned}
\end{equation}
The last fraction sums \eqref{eq:high} to infinity. The second
inequality is a 15-term rational square-root check by the preceding
rule, applied to each entire summand. Thus
$\per X/\fa>1+9u/20$.

For comparison, the alternating series for $d_n/n!$ and
$(1+y)\log(1+y)\le y+y^2/2$ for $y\ge0$ give
\[
 \log\frac{d_n}{m^n\fa}
 \le\frac1{2m}+\frac3{(n+1)!}<\frac{51}{100m}.
\]
Using \eqref{eq:zero} and $\exp(s)\le1/(1-s)$ for $0\le s<1$ gives
$\ps/\fa-1<13/(25m)$. Finally
$(9/20)(27/25)^2-13/25>1/1200$, as required.

\subsection{Orders 4 through 21}\label{sub:cert}
We give the complete certificate semantics. The only inputs besides
$n$ and the radius in \eqref{eq:radii} are lists of integer coefficients
and monomials. For a bipartite multigraph $G$ with edge multiplicities
$m_{ij}$ let
\[
 t_G(Z)=\sum_{\rho,\kappa}\prod_{i,j}
     Z_{\rho(i),\kappa(j)}^{m_{ij}},\qquad
 \bar t_G(Z)=\tfrac12(t_G(Z)+t_G(Z^T)).
\]
All maps from the row and column vertices to the respective label sets
are allowed, independently. We use the transpose average since the
target is invariant under transpose and both evaluations of every
weighted square are nonnegative. In particular identifying a graph
with its transpose does not require a symmetric matrix.

\begin{lemma}\label{lem:graph}
An isolated vertex contributes a factor $n$, a vertex of degree one
gives zero, and a component of two parallel edges contributes one.
After these rules every remaining averaged moment has absolute value
at most one.
\end{lemma}
\begin{proof}
The first rules follow from the free summation, the zero margins and
$\norm Z^2=1$. For a graph of minimum degree at least two,
fix the column labels and sum absolute products at each row vertex.
H\"older's inequality with exponent the row degree $d$ and
$\norm{v}_d\le\norm{v}_2$ bound this by the product of the Euclidean
norms of the selected columns, with multiplicities. Summing over
each column vertex of degree $e$ now costs at most
$\sum_j\norm{Z_{\cdot j}}_2^e\le1$. The same proof applies to $Z^T$.
\end{proof}

Expand $1-\ps/\fa+\sum_{k=2}^{\min(n,6)}H_k(RZ)$ in averaged moments.
For each $k$, take a row and a column permutation of the $k$ slots.
Their cycles supply the two vertex sets. Each slot is one edge between
its two cycles, and the coefficient is the product of the two signs
times $A_k R^k/k!$. This is the distinctness expansion of
\S\ref{sub:quartic}. For example the unique pair of derangements
at $k=2$ gives a double edge and contributes $A_2 R^2/2$.

\subsubsection*{The weighted squares}
Use two ordered distinct external rows $i_0,i_1$ and two ordered
distinct external columns $j_0,j_1$. A \emph{flag} is the product
of entries $Z_{i_rj_s}$ specified by a list of pairs $(r,s)$
with $0\le r,s\le2$, summed over any internal labels $i_2,j_2$
that occur. An internal label is shared within a flag, unrestricted,
and summed afresh in each factor of a product of flags. The empty
flag is one. For example $[(0,2),(1,2)]$ means
$\sum_b Z_{i_0b} Z_{i_1b}$.

Each block in the data gives a weight list $W$ on external
indices only, a list of flags $f_h$, and an integer matrix $C$ whose
rows are the lists named \texttt{squares}. The denominator $L=10^{10}$
is applied before squaring. Subtract the transpose average of
\begin{equation}\label{eq:block}
 \sum_{\substack{i_0\ne i_1\\j_0\ne j_1}}
 \left(\prod_{(r,s)\in W} X_{i_rj_s}\right)
 \sum_\ell\left(\frac{\sum_h C_{\ell h}f_h}{L}\right)^2 .
\end{equation}
It is nonnegative since $X\in\Om_n$. An unweighted block uses
82 flags of degree at most three. Blocks with one or two weight
entries use 21 flags of degree at most two. Each identity has degree
at most six in $Z$.

\subsubsection*{Expansion and residual bound}
Use $C^TC$ and double the off-diagonal terms. In a product of two
flags rename label 2 on each side of the second flag to 3, even in
a square. Choose the $d$ weight entries contributing $RZ$ in
$X=P+RZ$ and multiply by $R^d/(L^2 n^{|W|-d})$. Expand the two
inequalities between external labels by inclusion-exclusion, merging
the corresponding vertices in the equality terms. Retain a factor
$n$ for each unused external vertex after the merges. Apply
Lemma~\ref{lem:graph}. Combine like moments by simultaneous relabeling
within each vertex class and by transpose. Concretely one may try
all row orders of the multiplicity matrix, sort its columns and
retain the least representation over both orientations.

Let $b_G$ denote the coefficients after subtracting the blocks,
with $b_{\varnothing}$ the constant. By Lemmas~\ref{lem:tail}
and~\ref{lem:graph},
\begin{equation}\label{eq:resid}
 G(X)\ge b_{\varnothing}
 -\sum_{G\ne\varnothing}|b_G|-\sum_{k=7}^n T_{n,k}(R).
\end{equation}
Linear independence of the moments is unnecessary.
The exact lower bounds in Table~\ref{tab:finite} exceed $1/2000$.
For instance, at $n=4$ the last sum vanishes and the bound is
$12711575461373209563423/25000000000000000000000000$.
Since $m\ge3$, this completes Proposition~\ref{pr:outer}.

\begin{table}[tb]
\caption{Outer and inner estimates, in millionths, rounded down.
The outer column bounds $G(X)$ on the sphere. The inner column
bounds $G(X)/\norm{X-\xs}^2$ on the face for $X\ne\xs$ in the
ball of radius $\innerR$.}\label{tab:finite}
\centering
\begin{tabular}{@{}rrr@{\qquad\qquad}rrr@{}}
\toprule
$n$ & Outer & Inner & $n$ & Outer & Inner\\
\midrule
4&508&25168&13&3097&363677\\
5&3963&58451&14&3325&373102\\
6&19496&77311&15&4000&380740\\
7&23463&105255&16&4220&387058\\
8&21331&95248&17&4513&392374\\
9&17051&106262&18&4560&396911\\
10&13276&62916&19&4544&400832\\
11&7780&31974&20&4491&404258\\
12&2784&351758&21&4385&24350\\
\bottomrule
\end{tabular}
\end{table}

\section{The inner comparison in finite orders}\label{sec:inner}
Write $B_0=\xs-P$, $\Delta=X-\xs$ and $s=\norm\Delta$.
The tangent space $\mathcal T$ consists of matrices with zero margins
and zero diagonal at the tail labels. The Frobenius projection of $P$
on the affine hull $\xs+\mathcal T$ is invariant under simultaneous
permutations of the tails, so it lies on the extended line $X(u)$.
On that line the squared distance is
\[
 \frac1m-\frac{2u}{m}+\beta u^2,\qquad
 \beta=\frac{m^2+m-1}{m(m-1)}.
\]
Consequently the projection is $X(t_0)$, where
\begin{equation}\label{eq:proj}
 t_0=\frac{m-1}{m^2+m-1},\qquad
 q=\frac1m-\beta t_0^2,\qquad d=\sqrt\beta\,|t-t_0|.
\end{equation}
Orthogonality and the triangle inequality give
\begin{equation}\label{eq:S}
 \norm{B_0}^2=q+d^2,\qquad
 s\le S:=\sqrt{\innerR^2-q}+d
 \quad\text{when }\norm{X-P}\le \innerR.
\end{equation}
On $\one^\perp$ the matrix $B_0$ acts by $-b$ on the zero-sum tail
vectors and by $t-a$ on their orthogonal complement there. Thus
$\norm{B_0}_{\op}=b$ since $0<t\le a\le b$.

\subsection{A projected coefficient bound}
For the projected Gram matrix and related completion estimates at a
scalar reference see \cite[Appendices F.1 and F.4]{L0}. Here we track
whether the exceptional row and column survive in each complementary minor.
For $V\in\mathcal T$ the term of degree $k$ in the Taylor expansion
of $\per(\xs+V)/\fa$ is
\begin{equation}\label{eq:Taylor}
 F_k(V)=\fa^{-1}\sum_{|I|=|J|=k}
   \per\xs[I^c,J^c]\,\per V[I,J].
\end{equation}
We use the empty permanent one. Selecting the $k$ entries from $V$
proves the identity. We have $F_0=\ps/\fa$ and $F_1=0$ on $\mathcal T$.
The inner bound requires a lower bound on $F_2$ and upper bounds on
$|F_k|$ for $k\ge3$.

Fix $k\ge3$ and put $h=k-1$. For $h$-subsets $I,J$ define
\begin{equation}\label{eq:dist}
 \cC_V(I,J)=\fa^{-1}
 \sum_{\substack{i\notin I\\j\notin J}} V_{ij}\,
 \per\xs[(I\cup\{i\})^c,(J\cup\{j\})^c].
\end{equation}
Distinguishing one entry among the $k$ selected gives
$F_k(V)=k^{-1}\sum_{I,J}\cC_V(I,J)\per V[I,J]$.

Let $Q=I_n-P$. In $(\RR^n)^{\otimes h}$ let $v_I$ be the sum of
elementary tensors over the $h!$ orderings of $I$, divided by $\sqrt{h!}$.
Let $W$ have columns $Q^{\otimes h}v_I$. Since $QVQ=V$,
\[
 (W^T V^{\otimes h}W)_{IJ}=\per V[I,J].
\]
Indeed each bijection occurs $h!$ times before normalization.
Using $Q^2=Q=Q^T$ and expanding its identity part gives the Gram matrix
\begin{equation}\label{eq:gram}
 G_{IJ}:=(W^TW)_{IJ}=\per Q[I,J]
 =\sum_{j=0}^{|I\cap J|}\binom{|I\cap J|}{j}(h-j)!(-1/n)^{h-j}.
\end{equation}
Define the symmetric bilinear form
\[
 L_k(V,U)=k^{-2}\tr(\cC_V G\cC_U^T G).
\]
It is the Frobenius inner product of $W\cC_V W^T/k$ and
$W\cC_U W^T/k$. We have
\begin{equation}\label{eq:bound}
 \begin{aligned}
 |F_k(\Delta)|
 &=\left|\ip{W\cC_\Delta W^T/k}{\Delta^{\otimes h}}_F\right|
 \le\sqrt{L_k(\Delta,\Delta)}\,s^h\le M_k s^k,\\
 M_k^2&=\max_{0\ne V\in\mathcal T}\frac{L_k(V,V)}{\norm V^2}.
 \end{aligned}
\end{equation}
The bound uses all tangent constraints on one entry and both margin
constraints on the other $h$ entries. For $F_2$ the analogous
polarization and the needed minimum are
\begin{equation}\label{eq:L2}
 L_2(V,U)=\frac1{2\fa}
 \sum_{\substack{i\ne r\\j\ne c}} V_{ij}U_{rc}
    \per\xs[\{i,r\}^c,\{j,c\}^c],\qquad
 g_n=\min_{0\ne V\in\mathcal T}\frac{L_2(V,V)}{\norm V^2}.
\end{equation}

\subsection{Five edge types}\label{sub:five}
A symmetric bilinear form $L$ equal to one of these $L_k$ is invariant
under simultaneous permutations of tail labels and transposition.
A basis of $\mathcal T$ is
\[
 V_{ij}=E_{00}+E_{ij}-E_{i0}-E_{0j},\qquad 1\le i\ne j\le m .
\]
Its coordinates are the off-diagonal entries of the tail matrix $H$ in
\[
 V=\begin{pmatrix}h_0&y^T\\x&H\end{pmatrix},\qquad
 x=-H\one,\quad y=-H^T\one,\quad h_0=\sum_{ij}H_{ij}.
\]
It suffices to know the values of $L(V_{12},V_{ij})$ for
\begin{equation}\label{eq:types}
 (i,j)=(1,2),(2,1),(1,3),(2,3),(3,4)
 \quad\text{in order } A,B,C,D',E.
\end{equation}
Set $E=0$ if $m=3$. Indeed, two directed edges may be interchanged,
reversed together or relabeled. The possibilities are equal edges,
reversals, a common origin or destination, consecutive edges without
reversal, and disjoint edges.

Put $w=\norm H^2$, $\tau=\tr(H^2)$, $\ell=\norm x^2+\norm y^2$,
$j=x^Ty$, $z=h_0^2$. Summing the products of coordinates in these
five classes gives
\begin{equation}\label{eq:quot}
 \frac{L(V,V)}{\norm V^2}=
 \frac{Aw+B\tau+C(\ell-2w)+2D'(j-\tau)+E(z+w+\tau-\ell-2j)}
 {w+\ell+z}.
\end{equation}
The first two sums are $w,\tau$. Common origins and destinations
give $\ell-2w$ after excluding equal edges. Both orientations of
consecutive edges give $2(j-\tau)$. Subtraction from $z$ gives the
remaining sum.

The extrema in \eqref{eq:quot} are the extreme values among the
rows of Table~\ref{tab:modes}. To see completeness, first split $H$
into symmetric and skew parts. In the symmetric part the first two
rows fit the margins, since their row sums are $(m-1)\one$ and
$(m-2)u$. In the skew part the third row fits every zero-sum margin
by its row sum $mu$. What remains has zero margins. The spaces
are orthogonal for the polarizations of all five quantities by
symmetry and the margin identities. The symmetric residual is zero
at $m=3$ and contains the alternating weights on a four-cycle at
$m\ge4$. The skew residual contains the difference of an oriented
three-cycle and its transpose. This proves the claim.

\begin{table}[tb]
\caption{Substitutions for \eqref{eq:quot}. Here $r=m(m-1)$,
$\sum_i u_i=0$, $\norm u=1$. Specified entries are off the diagonal.
The last two rows use matrices of unit Frobenius norm with zero margins.}
\label{tab:modes}
\centering
\begin{tabular}{@{}lccccc@{}}
\toprule
Tail $H$ & $w$ & $\tau$ & $\ell$ & $j$ & $z$\\
\midrule
$H_{ij}=1$ & $r$ & $r$ & $2r(m-1)$ & $r(m-1)$ & $r^2$\\
$H_{ij}=u_i+u_j$ & $2(m-2)$ & $2(m-2)$ & $2(m-2)^2$ & $(m-2)^2$ & $0$\\
$H_{ij}=u_i-u_j$ & $2m$ & $-2m$ & $2m^2$ & $-m^2$ & $0$\\
Skew & $1$ & $-1$ & $0$ & $0$ & $0$\\
Symmetric, $m\ge4$ & $1$ & $1$ & $0$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Evaluating the five entries}\label{sub:evaluate}
Here are finite counting rules to reconstruct all the entries from $n$.
For a complementary permanent in \eqref{eq:dist} or \eqref{eq:L2}, let
$q'=n-k$. Let $i,j$ indicate whether the deleted row and column sets
include $0$, and let $l$ be their number of common tail labels. There
are $r'=m-2k+i+j+l$ forbidden diagonals in the complement. Write
\[
 N(q',r')=\sum_{a'=0}^{r'}(-1)^{a'}\binom{r'}{a'}(q'-a')!,
 \qquad (T,U,B')=D(t,a,b).
\]
By inclusion-exclusion $N$ counts the allowed bijections.
The complementary permanent multiplied by $D^{q'}$ equals
\begin{equation}\label{eq:completion}
 \begin{cases}
 (B')^{q'}N(q',r') & i=j=1,\\
 U(B')^{q'-1}N(q',r') & i+j=1,\\
 T(B')^{q'-1}N(q'-1,r')\\
 \quad{}+U^2(B')^{q'-2}\big(N(q',r')-N(q'-1,r')\big) & i=j=0.
 \end{cases}
\end{equation}
The last case splits according to whether $0$ is fixed. Its
second term is omitted if $q'=1$. The first case covers the empty
complement. Equation~\eqref{eq:L2} now requires at most sixteen products
for each pair of edges.

For $k\ge3$ and basis directions $V=V_{ij}$ use the integer matrices
$\widehat C_V=\fa D^{n-k}\cC_V$, $\widehat G=n^h G$ and
$H_V=\widehat C_V\widehat G$. By symmetry of $\xs$ we have
$\widehat C_{V^T}=\widehat C_V^T$, so
\begin{equation}\label{eq:trace}
 L_k(V_{12},V_{ab})=
 \frac{\sum_{I,J} H_{V_{12}}(I,J)\,H_{V_{ba}}(J,I)}
 {(\fa D^{n-k}n^h k)^2}.
\end{equation}
In particular the second edge is reversed.

The following orbit count makes these sums small. Distinguish $d'$
labels. Group a pair of $h$-sets by their intersections with the
distinguished labels and their overlap $l$ on the remaining $N'=n-d'$
labels. If their residual sizes are $u,v$, the multiplicity is
$\binom{N'}u\binom ul\binom{N'-u}{v-l}$. For $H_{V_{12}}$, distinguish
$0,1,2$. In the matrix product, enumerate the intermediate set's
intersection with the distinguished labels. On the other labels
split the universe into the intersection, first set only, second set
only and neither. The four sizes are $l,u-l,v-l,N'-u-v+l$.
For each choice of counts in these cells completing the intermediate
set to size $h$, multiply the four binomial counts. Its two overlaps
are thereby known. Finally evaluate \eqref{eq:trace} distinguishing
$\{0,1,2,a,b\}$ and relabeling the relevant ordered triples for the
two factors. This computation uses only the two set sizes and the
stated intersections. A second implementation factors the Gram
operation through incidences between subsets of different sizes.

\subsection{Finite comparisons}
For $5\le n\le20$ and $s>0$, \eqref{eq:S} and \eqref{eq:bound} give
\begin{equation}\label{eq:innercheck}
 \frac{\per X-\ps}{\fa s^2}\ge
 g_n-\sum_{k=3}^n M_k S^{k-2}>\frac1{50}.
\end{equation}
The last comparison is given by \eqref{eq:completion}--\eqref{eq:trace}
and Tables~\ref{tab:finite}--\ref{tab:modes}, using the upward
square-root rule of \S\ref{sub:middle}.

At $n=4$, the computations give
\[
 g_4=\frac{11}{24},\quad
 M_3^2=\frac{272}{81},\quad M_4^2=\frac{25}{9},\quad
 q=\frac3{11},\quad d^2=\frac3{352},\quad
 q+d^2=\frac9{32},\quad S<\frac{121}{500}.
\]
The constant-tail quadratic quotient is $8/11$.
If $0<s\le1/5$, the loss $M_3s+M_4s^2$ is less than $434/1000$.
If $s>1/5$, let $f=(\xs-X(t_0))/d$, a unit constant-tail direction.
By orthogonality at the projection,
\[
 s^2+2d\ip f\Delta+9/32\le R_4^2,\qquad
 \frac{|\ip f\Delta|}{s}
 \ge\frac{s^2+9/32-R_4^2}{2ds}>\frac7{10}.
\]
The final ratio is increasing in $s$ since $R_4^2>9/32$, and the
last bound holds at $s=1/5$. The quadratic quotient is therefore at
least $11/24+(8/11-11/24)\,49/100>59/100$, while
$M_3 S+M_4 S^2<55/100$. Both cases give the required bound.
The case $s=0$ is immediate. This proves Proposition~\ref{pr:inner}
through order 20.

\section{A uniform inner estimate from order 21}\label{sec:largeinner}

We adapt the tensor estimate of \cite[Lemma~4.1 and (8.8)]{L0}.
Here the two different eigenvalues of $B_0$ on $\one^\perp$ enter
only through its operator norm. Recall the projected tensors of
\S\ref{sec:inner}, now taken in degree $k$. Put
\[
 w_k=\sqrt{A_k}\, Q^{\otimes k}\sum_{|I|=k}v_I,\qquad
 c_k=\norm{w_k}^2.
\]
For any zero-margin matrix $Y$,
\begin{equation}\label{eq:tens}
 H_k(Y)=\ip{w_k}{Y^{\otimes k}w_k},\qquad c_k=H_k(Q).
\end{equation}
The first identity follows by summing over the two $k$-sets, and
the second by projection.

Consider the functional $L\mapsto
\ip{w_k}{(L\otimes I^{\otimes(k-1)})w_k}$ on operators of
$\one^\perp$. Its representing matrix, extended by zero on $\one$,
is invariant under all simultaneous coordinate permutations. Hence
it has constant diagonal and constant off-diagonal and is scalar on
$\one^\perp$. Its trace is $c_k$, so the scalar is $c_k/m$.
The same holds in every slot. For any arrangement of $j\ge2$ copies
of $\Delta$ and $k-j$ copies of $B_0$, we obtain
\begin{equation}\label{eq:slot}
 \left|\ip{w_k}{(Y_1\otimes\cdots\otimes Y_k)w_k}\right|
 \le\frac{c_k}{m}s^j b^{k-j}.
\end{equation}
Indeed move one $\Delta$ to the left as $\Delta^T$ and keep one on
the right. The resulting two vectors have norms
$\sqrt{c_k/m}\,s$ by the one-slot trace calculation applied to
$\Delta\Delta^T$ or $\Delta^T\Delta$. Bound the remaining factors
by their operator norms and apply Cauchy--Schwarz.

To compute $c_k$, select the identity entries in
$P+yQ=(1-y)P+yI_n$. Thus
\[
 \sum_{k=0}^n c_k y^k=
 \frac{\per(P+yQ)}{\fa}
 =(1-y)^n\sum_{j=0}^n\frac1{j!}
 \left(\frac{ny}{1-y}\right)^j.
\]
Through degree $n$ this agrees with
\begin{equation}\label{eq:series}
 \exp\left(n\sum_{\ell\ge2}\frac{\ell-1}{\ell}y^\ell\right).
\end{equation}

Expand $H_k(B_0+\Delta)$ in slots. The constants sum to $\ps/\fa$
and the linear terms sum to zero by stationarity on the face.
Keep $H_2(\Delta)=A_2s^2/2$ exactly, using \eqref{eq:low}.
For $k\ge3$ and $j\ge2$ use \eqref{eq:slot}. The total possible
loss after division by $s^2$ for $s>0$ is at most
\begin{equation}\label{eq:loss}
 \sum_{k=3}^{n}\frac{c_k}{m^{k/2}}
 \sum_{j=2}^k \binom kj (\sqrt m\,b)^{k-j}(\sqrt m\,s)^{j-2}.
\end{equation}

Let $m\ge20$. We use the rational bounds
\[
 m^{-1/2}\le\sqrt m\,b<v=\frac9{40},\qquad
 \sqrt m\,s\le \sqrt m\,S<z=\frac{47}{100}.
\]
For the first, $t\le1/(m+1)$ and
$\sqrt m\, b=(1+t/(m-1))/\sqrt m$.
For the second, $mq=1-(m-1)/(m^2+m-1)>1-1/m$. By
\eqref{eq:der}, \eqref{eq:star} and \eqref{eq:proj},
\[
 |t-t_0|=\frac{m(m-1)}{D(m^2+m-1)},\qquad
 \sqrt m\,d\le\frac{2}{d_{m-1}}<10^{-4},
\]
where $D\ge m(m-1)d_{m-1}$ and $\beta<2$.
Thus \eqref{eq:S} gives
$\sqrt m\,S<\sqrt{(27/25)^2-1+1/20}+10^{-4}<z$.

By \eqref{eq:series}, $c_k/m^{k/2}\le C_k$ for $k\le n$,
where $A=21/20$ and
\[
 F(x)=\sum_{k\ge0} C_k x^k=
 \exp\left(A\sum_{\ell\ge2}\frac{\ell-1}{\ell}v^{\ell-2}x^\ell\right).
\]
This follows coefficientwise from $n/m\le A$ and $m^{-1/2}\le v$.
Set $x=v+z$ and $u=vx$. Directly,
\[
 \log F(x)\le A x^2
 \left(\frac12+\frac{2u}{3}+\frac{3u^2}{4}+\frac{u^3}{1-u}\right)
 <\frac7{22}.
\]
Bounding the ratios of exponential terms from degree two on by $7/66$
gives
\[
 F(x)<1+\frac7{22}+\frac{(7/22)^2}{2(1-7/66)}
 =\frac{3569}{2596}<\frac{11}{8}.
\]
The sum in \eqref{eq:loss} is at most
\[
 \frac{F(x)-F(v)-z F'(v)-C_2z^2}{z^2}.
\]
Since $C_2=A/2$, $C_3=2Av/3$ and $C_4\ge A^2/8$, keeping
terms through degree four in the subtractions gives the strict upper bound
\[
 \frac{3/8-(A/2)x^2-(2Av/3)(v^3+3zv^2)-(A^2/8)(v^4+4zv^3)}{z^2}
 =\frac{4303705611}{9048064000}<\frac{12}{25}.
\]
The retained quadratic contributes at least $1/2$. This proves
Proposition~\ref{pr:inner} for all $n\ge21$, hence completes the
proof of Theorem~\ref{thm:main}.

\section{Verification and scope of the computation}\label{sec:check}

The supplement at \doi{10.5281/zenodo.25108867} contains the article,
a numbered proof, all eighteen files of integer squares, and two
implementations of each finite comparison. From the extracted root run
\texttt{python3 -B reproduce.py} with Python 3.11 or later.
The driver verifies the manifest. Only the standard library is needed
for the arithmetic.

\begin{itemize}
\item The outer programs independently expand \eqref{eq:block},
bound all residual moments and tails, and verify the analytic
constants. One enumerates signed derangements of slots, the other
uses set partitions. As an additional test the blocks are evaluated
directly at nonsymmetric rational examples and compared with the
reduced expressions. These examples serve only as tests.
\item The inner programs independently evaluate the complementary
permanents and quadratic forms. One uses the four cell counts in
\S\ref{sub:evaluate}, the other uses subset incidence operators and
includes direct small-order evaluations.
\item The proof uses integers and rational inequalities. The search
for the weighted squares used numerical semidefinite optimization
with Clarabel and numerical factorization followed by rounding.
Only the resulting integer coefficients enter \eqref{eq:block}.
Any error introduced in the search must be absorbed in the explicit
residual cost of \eqref{eq:resid}.
\end{itemize}

The accompanying Lean 4.33.1 development checks the stationary candidate,
its value and first variation, strict local minimality, the two-row
inequality and the single-sphere reduction. The formal proof of the two-row
inequality uses induction and a real quadratic form, providing the
positive equality case as well. It also verifies the local minimum
and sublevel conclusions of Corollary~\ref{cor:shell}, including
strict descent to any smaller sphere. It derives the global
conclusion from the two comparison hypotheses. The estimates proving
those hypotheses are the ordinary mathematical arguments and exact
computations in \S\S\ref{sec:match}--\ref{sec:largeinner}.
The archive lists each audited declaration and its hypotheses.

\subsection*{Acknowledgment and disclosure}
AI systems assisted extensively with the research, proofs, computation,
formalization and writing. Separately written checks help detect
implementation errors. This preprint has not undergone independent
specialist review. Priority remains open to further evidence.

\end{document}